\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,left=1.10in,right=1.10in,top=1in,bottom=1in,headheight=15pt,headsep=20pt]{geometry}
\usepackage[T1]{fontenc}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage{newtxtext}
\usepackage{amsmath,amsthm,newtxmath}
\usepackage{microtype,booktabs,xcolor,fancyhdr}
\definecolor{teal}{HTML}{14615A}
\definecolor{ink}{HTML}{1B2D3D}
\definecolor{muted}{HTML}{4E6372}
\usepackage[linkcolor=teal,citecolor=teal,urlcolor=teal,colorlinks,bookmarksopen,pdftitle={Equal rivals determine minimax regret in plurality choice},pdfauthor={Joshua Nunley}]{hyperref}
\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{0pt}{-17pt}{7pt}{\normalfont\fontsize{17}{20}\selectfont\bfseries\color{ink}}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}{-11pt}{4pt}{\normalfont\sffamily\fontsize{12}{15}\selectfont\bfseries\color{teal}}}
\makeatother
\renewcommand{\subsectionmark}[1]{}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\newcommand{\E}{\mathbb E}

\newcommand{\ind}[1]{\mathbf1_{\{#1\}}}

\newcommand{\topic}[1]{\section{#1}}
\newcommand{\repo}{https://github.com/joshnunley/plurality-formula/blob/v1.0.0}
\newcommand{\notes}[2]{\href{\repo/proofs/2026-12-#1/#2.md}{\texttt{\detokenize{#2}}}}
\newcommand{\file}[2]{\href{\repo/#1}{\texttt{\detokenize{#2}}}}
\begin{document}
\color{ink}
\thispagestyle{empty}
{\fontsize{24}{27}\selectfont\bfseries Equal rivals determine minimax regret\\in plurality choice\par}
\vspace{6pt}
{\large Joshua Nunley\par}
\vspace{6pt}
\textbf{Abstract.}
We observe independent first choices from the covered part of a population.
The remaining voters, a known fraction, can support anyone.
How much population support can a decision based on the sample cost in the worst case?
We give the exact minimax value for every positive sample size and every finite number of candidates.
It suffices to choose a number of active candidates and a single gap.
One candidate leads by this gap, the other active candidates have equal shares,
and all missing votes go to the leader.
Below the previously known minimax cutoff, every worst comparison for Plurality has this form.
The active field can be smaller than the available field.
We give a rational procedure for evaluating the formula.
For full reports allocating a unit of payoff among the options, we
characterize the sets of reports that preserve this value. Two observations
at full coverage suffice to test the condition.
The computer-assisted proof assumes stated error bounds for floating-point operations
and elementary functions. Its largest finite step uses two transfers between rivals
and a lower bound over all possible histories of the remaining names.

\topic{The value problem}\label{model}
A sample winner can be a poor choice for two reasons.
The sample may overstate its support among voters we can reach, and the voters we miss
may all prefer a rival. The two effects interact. A field of many nearly equal
candidates gives the leader many ways to lose, but spreading the opposition too
thinly may leave no rival with a competitive count. The problem is to find the worst
combination of these effects, allowing even the number of serious rivals to vary.

Let $M\ge2$ names be available. Write $p$ for the distribution of first choices
in the covered group and $v$ for that in the missing group. Observe $n\ge1$
independent draws from $p$. The population shares are
$\sigma=(1-\varepsilon)p+\varepsilon v$, where $0\le\varepsilon<1$ is known.
Both distributions are fixed before sampling. A rule may use the ordered sample
and independent randomization. Its choice $J$ costs $\max_i\sigma_i-\sigma_J$.

Put $d=\varepsilon/(1-\varepsilon)$. Measure regret in units of covered mass.
Writing $q_j(p)$ for the probability of choosing $j$, we obtain the minimax regret
\begin{equation}\label{value}
 V_{M,n}(d)=\min_q\max_{p,i}\left\{p_i-\sum_j p_j q_j(p)+d(1-q_i(p))\right\}.
\end{equation}
Indeed, for a fixed comparison name $i$, maximizing over $v$ allows all missing
votes to go to $i$. The rule space is a finite product of simplexes, and all win
probabilities are polynomials. Hence the extrema exist. Multiply $V_{M,n}$ by
$1-\varepsilon$ to recover regret as a fraction of the population.

Plurality draws uniformly from the names tied for the largest sample count.
Let $Q_i(p)$ denote its win probability. Define the \emph{trial} with $k$ names
and gap $h$ by the shares
\[
  p_i=h+\frac{1-h}{k},\qquad
  p_j=\frac{1-h}{k}\ \ (k-1\text{ rivals}),\qquad
  p_j=0\ \ (\text{otherwise}).
\]
Write $B_{k,n}(h)=Q_i(p)$ in this trial. When $h=1$ all the rivals have zero share.
This convention completes the interval without adding positive regret.

\begin{thm}[Equal-rival formula]\label{main}
For $M\ge2$, $n\ge1$ and $d\ge0$,
\begin{equation}\label{formula}
\boxed{\displaystyle
 V_{M,n}(d)=\max_{2\le k\le M}\ \max_{0\le h\le1}
                   (d+h)\bigl(1-B_{k,n}(h)\bigr).}
\end{equation}
Let $L$ be the largest cell count in $n$ uniform draws from $M$ names and put
\[
 c_M=\frac{M\E L-n}{M-1},\qquad d_M=\frac1{c_M}.
\]
For $d<d_M$, every maximizing pair $(p,i)$ for Plurality in~\eqref{value}
is a trial with $0<h<1$, up to labeling. Conversely every maximizing trial
gives such a pair. For $d\ge d_M$, $k=M,h=0$ attains~\eqref{formula},
and the value is $d(1-1/M)$.
\end{thm}

The earlier cutoff theorem \cite[Theorems 1 and 2]{cutoff} determines
\emph{which rule to use}. Plurality is minimax precisely for $d\le d_M$.
Above the cutoff, independently retaining a ballot with probability $d_M/d$
and replacing it otherwise by a fresh uniform name, then applying Plurality,
is minimax. The new question is \emph{how large the regret is} when the
guarantee based on knowing $p$ exactly can no longer be attained.
Even at $d=0$, maximizing the regret of the known optimal rule involves
an arbitrary multinomial distribution. Theorem~\ref{main} reduces that
problem to $M-1$ univariate polynomials of degree at most $n+1$.
For example, with seven ballots, seventeen available names and complete coverage,
exactly sixteen names should have positive share in a worst election
(Section~\ref{evaluation}). Section~\ref{payoffs} uses the result for a
second problem in which each observation gives a complete allocation of
value. Sections~\ref{transfers}--\ref{seam} prove the exclusion that
makes the formula exact.

\subsection{Related results}
Classical multinomial selection \cite{bem} studies the probability of
selecting a most likely cell. A loss here depends also on \emph{which}
inferior cell is selected and how much support separates the two.
Even with a fixed largest gap, the loss on an error need not be constant.
One cannot simply use a configuration that minimizes probability of correct selection.
For other selection procedures, Tovey~\cite{tovey} also shows that an equal-rival
configuration can fail to minimize that probability.
Stoye's binomial experiment with limited validity
\cite[Proposition 7 and Corollary 8, pp.~19--20 of the author's version]{stoye}
already addresses the binary decision, with $a=1-\varepsilon$, $b=\varepsilon$
and contrast $2p_1-1$. The issue of unequal positive rivals begins with three names.
The permutation lower bound below uses the same invariance principle as in
\cite{lehmann,cutoff}. Our results concern independent sampling from
one covered distribution, with no assumption on how $v$ relates to $p$.

\subsection{Proof of the value theorem from the shape of a worst election}
Write $T(p)=\sum_jp_jQ_j(p)$ and
\[
 R(p,i)=p_i-T(p)+d(1-Q_i(p)).
\]
If a name has zero share, it cannot win because $n\ge1$.
Consequently $R$ at a trial is exactly the objective of~\eqref{formula}.

\begin{lem}[Lower bound for every rule]\label{lower}
Each trial value is at most $V_{M,n}(d)$.
\end{lem}

\begin{proof}
Take the trial, assign all missing mass to $i$, and permute all $M$ names
uniformly. Conditional on any sample of positive predictive probability,
a largest count maximizes posterior expected population share. Indeed,
pair every assignment with the one interchanging two labels.
In each pair, placing the larger covered share at the larger count has
at least as large a likelihood, and also puts the weakly larger population
share there. Tied covered shares give equal likelihood under interchange,
even when only one of the two names receives the missing mass.
The same argument covers zero shares with $0^0=1$.
Thus Plurality minimizes average loss, which by symmetry equals its loss at
the original trial. The worst loss of any rule bounds this average from above.
\end{proof}

The new exclusion needed below the cutoff is the following.
Throughout, $m$ counts positive shares, while $M$ counts available names.

\begin{prop}[Exclusion on each face]\label{exclude}
Let $m\ge2$. Assume $d<d_m$ and take a worst pair for Plurality on $m$ names, all of
whose shares are positive. If $i$ leads strictly then the other shares are equal.
\end{prop}

\begin{proof}[Proof of Theorem~\ref{main} given Proposition~\ref{exclude}]
We use two facts from \cite[equations (A) and (B)]{cutoff}, stated here with
the field size $j$ arbitrary. Plurality has regret at most $d_j(1-1/j)$
at $d=d_j$. Below that point, the comparator in every worst pair leads strictly.

For $d\ge d_M$ use the replacement rule described above with retention
$\rho=d_M/d$. The new sampling law is $p'=\rho p+(1-\rho)\mathbf u$,
where $\mathbf u$ is uniform. All differences of coordinates in $p'+d_M v$
are $\rho$ times those in $p+dv$. The endpoint bound therefore gives the
upper bound $d(1-1/M)$, matched by Lemma~\ref{lower} at the uniform trial.

Now let $d<d_M$. At $k=M,h=0$, the derivative of $B_{M,n}$ in $h$ is
$\E L-n/M$, by differentiating the likelihood on samples won by $i$
(see also~\eqref{occupancy} below). Thus the derivative of the trial
objective is $(1-1/M)(1-dc_M)>0$. In particular the worst regret exceeds
$d(1-1/M)$. Take any worst pair. Its comparator leads strictly.
We cannot have $m=1$, which gives zero regret against that comparator.
Delete every inactive name. Neither the choice probabilities of the remaining
names nor the regret change. The pair is still worst on this face, since
every competitor on it extends by zeros. Moreover $Q_i\ge 1/m$ by the
pairwise exchange of counts. If $d\ge d_m$, apply the endpoint bound on
$m$ names and use $1-Q_i\le1-1/m$ for the slope above that endpoint.
This gives $R\le d(1-1/m)\le d(1-1/M)$, a contradiction.
In particular the reduction does not require monotonicity of $c_m$.

Proposition~\ref{exclude} now gives a trial, necessarily with $0<h<1$.
Its value bounds the minimax regret from above, while Lemma~\ref{lower}
bounds it from below. This proves the equality, both shape assertions,
and minimaxity of Plurality in this range.
\end{proof}

\topic{Evaluating the formula}\label{evaluation}
For a uniform sample on $k$ names, let $L_k$ denote its largest count.
Conditional on $L_k$, the distinguished candidate wins with probability $1/k$,
and on a win its count is $L_k$. Changing measure from the uniform sample gives
\begin{equation}\label{occupancy}
 B_{k,n}(h)=\frac1k\,\E\!\left[(1+(k-1)h)^{L_k}(1-h)^{n-L_k}\right].
\end{equation}
Indeed the factor inside the expectation is the likelihood ratio on that event.
This calculation includes ties without enumerating their multiplicities.

To find the law of $L_k$, use
$P_j(z)=\sum_{r=0}^j z^r/r!$ and $W_j(s)=s![z^s]P_j(z)^k$.
The number of ordered samples of length $n$ with $L_k\le j$ is $W_j(n)$.
From $P_j(P_j^k)'=kP_j'P_j^k$ one gets $W_j(0)=1$ and
\[
 sW_j(s)=\sum_{r=1}^{\min(j,s)}
       \binom sr\bigl((k+1)r-s\bigr)W_j(s-r).
\]
In particular all entries can be computed by integer arithmetic.

\subsection{A certified interval without a search over distributions}
The Bernstein coefficients $b_i$ of degree $n$ for $B_{k,n}$ are
\[
 b_i=\frac{k^{i-1}}{\binom ni}\E\binom{L_k}{i}\qquad(0\le i\le n).
\]
Expand $1+(k-1)h=(1-h)+kh$ in~\eqref{occupancy}.
Thus for the degree $n+1$ regret objective the coefficients are
\[
  \frac{(n+1-i)d(1-b_i)+i(1+d)(1-b_{i-1})}{n+1},
\]
with terms of zero weight omitted.
On any interval, its largest Bernstein coefficient bounds the maximum from
above since the basis is nonnegative and sums to one. The better endpoint
gives a lower bound. Split a currently largest upper bound at its midpoint.
The two new coefficient lists are the two edges of the triangle obtained by
repeatedly averaging adjacent entries. This follows by substituting $h/2$
and $(1+h)/2$ in the Bernstein expansion.

For rational $d$, these calculations give rigorous rational enclosures.
They terminate for every positive requested tolerance. Indeed on $[a,a+t]$
all coefficients of a fixed degree converge to the left endpoint value
uniformly in $a$ as $t\downarrow0$, by expanding in powers of $tu$ on
$x=a+tu$. Hence only finitely many dyadic subintervals can require splitting.
This method does not depend on shape restrictions on the objective.

\begin{center}
\begin{tabular}{@{}rcc@{}}
\toprule
Active names $k$ & Lower bound & Upper bound\\
\midrule
2  & .060865812937 & .060865812938\\
12 & .105638189575 & .105638189576\\
14 & .105776140452 & .105776140453\\
15 & .105795436444 & .105795436445\\
16 & \textbf{.105796565404} & \textbf{.105796565405}\\
17 & .105785983589 & .105785983590\\
\bottomrule
\end{tabular}
\end{center}
For $n=7,M=17,d=0$, the table shows selected rows of
\file{formula.py}{formula.py} with \mbox{\texttt{7 17 0 -{}-digits 12}}.
For $k=16$, $h=14795/65536$ already certifies the displayed lower bound.
All fifteen competing support sizes have upper bound below that number.
The closest competitor is $k=15$.
As a check, for $n=1,2$ Plurality selects a random ballot in distribution,
so the value is $(1-1/M)(1+d)^2/4$ for $d\le1$ and $d(1-1/M)$ for $d\ge1$.

\subsection{How the optimal trial changes with missing mass}
We give a further consequence of the trial representation.
This subsection uses two shape facts proved in the supplement
\cite{companion} and is independent of the exclusion proof.

\begin{prop}\label{monotone}
For fixed $n,k$, the optimal gap is unique. It is positive precisely for
$d<d_k$ and strictly decreases there. If $d_1<d_2$, every maximizing
support size in~\eqref{formula} for $d_1$ is at most every maximizing
support size for $d_2$.
\end{prop}

\begin{proof}
Write $W_k(d)$ for the maximum at fixed $k$ and $e=1-B_{k,n}$.
The function $e^{1/n}$ is concave on $[0,1]$
(\notes{19-plurality-session}{equal}). In that result one conditions on the
distinguished count, proves log-concavity of the conditional loss sequence
using balanced occupancy capacities, then bounds the variance of the count
conditional on loss. The conclusion is invariant under the affine change
of variable from the distinguished share to the gap.
Thus $\log((d+h)e(h))$ is strictly concave wherever the product is positive.
Its derivative in $h$ strictly decreases with $d$.
The derivative of the product at zero is $(1-1/k)(1-dc_k)$.
These claims give the gap assertions, including $d=0$ by direct right
differentiation of the product. For $n=1,2$ the formula above gives the
support assertion immediately.

Suppose $n\ge3$, $k<l$. Write $h_j(q)$ for the inverse trial gap at win
probability $q$, $1/j\le q<1$. Win probability increases with strictly
positive derivative on the interior, by changing one ballot from a rival to
the leader. The needed comparison is
\begin{equation}\label{ratio}
 \frac{d}{dq}\frac{1-h_l(q)}{1-h_k(q)}>0,\qquad 1/k\le q<1.
\end{equation}
More generally, write $v=v_r(q)$ for the rival mass giving $i$ win
probability $0<q<1$ at any rival proportions $r$ summing to one.
No leadership is required. From $r$ to $r'$ transfer relative mass
from currently largest rivals $a$ to smaller $b$ at rates $w_{ab}\ge0$ independent of $q$,
keeping $q$ fixed. Allow successive segments and zeros at their endpoints.
Use a common random priority to break ties before and after adding a ballot.
Let $L_{ij}$ be the probability on $n-1$ draws that $j$ wins and one more
vote for $i$ changes the winner to $i$. Differentiating on the last ballot
along this path, with parameter $t$, gives
\[
 \partial_t\log v=\sum_{a,b}w_{ab}\,
 \frac{1-L_{bi}/L_{ai}}
 {\sum_{j\ne i}(L_{ij}+r_j L_{ji})/L_{ai}} .
\]
Scale to $x=(1-v)/v>0$ on $i$ and $r$ elsewhere.
As $x$ increases with $q$, all pivot ratios displayed are nonincreasing
by the two-challenger and reversal comparisons
(\notes{19-plurality-hazard}{challengers}). In an active transfer
$L_{bi}<L_{ai}$ by swapping the two counts, and $L_{ia}/L_{ai}$ has
strictly negative derivative on the interior of the transfer. For the latter
strictness the reversal ratio has form $(1+r_a J/H)/(1+xJ/H)$,
where $J/H$ is nonincreasing and $xJ/H$ nondecreasing.
When both terms are positive their derivatives cannot vanish together.
The case $H=0$ gives $r_a/x$. The one-behind term $J$ is positive since
one can use the two names and at most one ballot elsewhere.
Integration gives $(d/dq)\log(v_{r'}(q)/v_r(q))>0$ for any nonzero
such transfer. See \notes{19-plurality-hazard}{quantiles} for endpoints.
Append zeros and transfer evenly from the $k-1$ old rivals to the $l-k$
new ones until all are equal. This gives~\eqref{ratio}, since
$1-h_j=jv/(j-1)$ for uniform rivals.

Write $q_j$ for the optimizing win probability. The optimum is unique and
continuous in $d$ by compactness, so $W_j'=1-q_j$ by bounding the value
increment between the increments at the two optimizers.
If $W_l\ge W_k$ and $q_l\ge q_k$, then for $D(q)=(1-q)(h_l(q)-h_k(q))$
we have
\[
 D(q_k)\le W_l-W_k\le D(q_l).
\]
But $D(q)=(1-q)(1-h_k(q))(1-(1-h_l(q))/(1-h_k(q)))$ has strictly
negative derivative wherever it is nonnegative, including throughout
$[q_k,q_l]$ by~\eqref{ratio}. Hence $q_k=q_l$. At this common optimum
the smaller field has nonpositive right derivative in $q$, and the larger
field has strictly smaller derivative, impossible since the latter optimum
is interior. Thus $(W_l-W_k)'>0$ whenever $W_l\ge W_k$.
Once weakly ahead, the larger field stays strictly ahead at every higher $d$.
\end{proof}

\topic{When full payoff reports have the same value}\label{payoffs}

Suppose each individual can allocate a unit of value among the $M$
options. Choosing option $j$ realizes the amount assigned to $j$.
We observe the \emph{whole} allocation $Y$ on each draw. How much
can one gain by using these reports in place of first choices?

Let $K$ be any nonempty Borel subset of the unit simplex on $M$ options.
The covered distribution is now an arbitrary law on $K$ with mean $p$.
Observe $n$ independent reports from this law. The uncovered mean $v$
can still be any point of the simplex. The objective is expected regret
for payoffs $p+dv$. Allow all measurable randomized decisions and use
infimum and supremum. Write the value as $V_K(n,d)$.

\begin{thm}[A two-observation test]\label{corners}
Always $V_K(n,d)\le V_{M,n}(d)$. The following conditions are equivalent.
\begin{enumerate}
\item $V_K(n,d)=V_{M,n}(d)$ for every $n\ge1,d\ge0$.
\item $V_K(2,0)=(1-1/M)/4$.
\item Each unit vector belongs to the closure of $K$.
\end{enumerate}
If $Y_i\le1-\eta$ on $K$ for some $i$ and $0<\eta\le1$, then
\begin{equation}\label{discount}
  V_K(2,0)\le \frac{1-1/M}{4}-\frac{\eta}{128M^3}.
\end{equation}
The linear order as $\eta\downarrow0$ is sharp for each fixed $M$.
The constant and its dependence on $M$ are bounds only.
\end{thm}

The upper bound uses a familiar device.
Stoye~\cite[Proposition 2 of the author's version]{finite} uses Bernoulli coarsening for bounded
outcomes. Chen and Guggenberger~\cite{cg} treat multiple treatments
under matched assignment and also consider random assignment.
Here a single observation gives all coordinates together and they have a
common budget. The coarsening argument for the simplex itself also
appears in the author's earlier working notes on large samples.
The converse asks exactly when coarsening preserves the
worst-case value over all laws on a restricted set of reports.

\begin{proof}
Draw a name conditionally from each report with probabilities given by
that report, independently across draws. These names are independent
with law $p$. Applying the optimal ballot rule proves the upper bound.
If every vertex can be approached, fix $\xi>0$ and choose $y^j\in K$
with $\|y^j-e_j\|_\infty\le\xi$. Any rule for reports induces a ballot
rule by replacing name $j$ with $y^j$. The means of the two experiments
then differ by at most $\xi$ in each coordinate, so their regrets under
this coupling differ by at most $2\xi$, uniformly in $p,v$. This proves
equality by letting $\xi$ decrease to zero. If the vertices are present, the rule obtained by coarsening
and using the optimal ballot rule has a worst law on the vertices.
Indeed a maximizing trial, with the missing mass assigned to its
distinguished option, gives such a law below the cutoff. At and above
the cutoff use the uniform trial. This asserts attainment against the
specified rule.
The second condition follows from the first by Section~\ref{evaluation}.

Suppose instead that a vertex $e_i$ is absent from the closure. Then
$\sup_{y\in K}y_i\le1-\eta$ for some $\eta>0$. For two observations we improve the
worst-case guarantee of coarsening over the unrestricted simplex.
The improvement is measured against the constant $C$ below. A correction
can cost payoff at some individual distributions.
For reports $y,z$ let $r_i(y)=0$ and $r_j(y)=y_j/(1-y_i)$ for $j\ne i$.
Choose according to the probability vector
\begin{equation}\label{improved}
    \frac{y+z}{2}+\alpha y_i\big(2z-e_i-r(y)\big),
             \qquad \alpha=\frac{\eta}{8M}.
\end{equation}
The correction sums to zero. At $i$ the possible deduction is at most
$\alpha y_i$. Elsewhere the deduction is at most
$\alpha y_j/\eta$, so every coordinate is nonnegative.

Take $k$ maximizing $p_k$, let $l$ be a second largest name, and set
\[
   u=M^{-1},\qquad C=(1-u)/4,\quad q=(e_k+\mathbf u)/2,
      \qquad D=\|p-q\|_2 ,
\]
where $\mathbf u$ is the uniform distribution.
The uncorrected rule in~\eqref{improved} has regret
$p_k-\|p\|_2^2=C-D^2$ by completing the square.
By independence and $p_i+p\cdot r(y)\le p_k+p_l$, the gain in
expected payoff from the correction is at least
\[
 \alpha p_i(2\|p\|_2^2-p_k-p_l)
  =\alpha p_i(p_k-p_l-2C+2D^2)
  \ge \alpha p_i(u/2-2D).
\]
Indeed $q_k-q_l=1/2$, and each coordinate changes by at most $D$.
Thus the saving relative to $C$ is at least
\begin{align*}
 D^2+\alpha p_i(u/2-2D)
 &\ge D^2/2+\alpha p_i(u/2-2\alpha p_i)\\
 &\ge D^2/2+\alpha(u/2-D)u/4\\
 &\ge \alpha u^2/8-\alpha^2u^2/32
 \ \ge\ \eta/(128 M^3).
\end{align*}
Here $2\alpha p_i\le u/4$ and $p_i\ge u/2-D$.
This proves~\eqref{discount} and the remaining implication.

Finally, for $0<\eta<1-u$ take all reports with $y_i\le1-\eta$.
This set contains the entire simplex contracted toward $\mathbf u$
by replacing a fraction $\eta/(1-u)$ of each vector by $\mathbf u$.
In the submodel supported on the contracted vertices, each draw
reveals the original label and
all payoff differences are multiplied by $1-\eta/(1-u)$ at $d=0$.
Thus the value on the capped set is at least $C-\eta/4$.
\end{proof}

For example, the theorem applies to nonnegative scores summing to
\emph{at most} one when all such reports are allowed. Distribute any
unspent amount equally among the coordinates. This preserves all payoff
differences, and the unit vectors remain available for the lower bound.
In~\eqref{improved} the correction uses other scores on a draw
with positive weight on option $i$. If this weight is always zero,
the uncorrected rule already has the saving in~\eqref{discount}.

\topic{Two transfers on a positive face}\label{transfers}

We prove Proposition~\ref{exclude} by contradiction. Fix a counterexample
on its positive face. Write $s=p_i$, let $a$ be a largest rival share,
and let $b\ge c$ be the two smallest rival shares, counted with multiplicity.
We use a letter for both a name and its share where unambiguous.
When only one rival is smaller than $a$, use the separate argument below.
There is nothing to exclude for $m\le2$.

\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Ballots $n$ & Positive names & Main exclusion\\
\midrule
1--30 & all & determinant and residual signs\\
31--39 & $m\ge5$ & two secant inequalities\\
31 and up & 3, 4 & low-dimensional signs and estimates\\
40--179 & 5--10 & ordered counts and share intervals\\
40--161 & $m\ge11$ & two transfers with variable multipliers\\
162--179 & $m\ge11$ & count estimates and local transfer tests\\
180 and up & $m\ge5$ & bounds in expected counts\\
\bottomrule
\end{tabular}
\end{center}

The table is a partition for the purpose of this proof.
Some of the calculations cover larger ranges. We give the common argument
and the central finite verification in detail. The mathematical supplement
\cite{companion} is part of the proof. It includes the longer derivations
of the other exclusions, details of sign tests and error allowances,
and the checking programs. We give the exact interfaces and routes into those
derivations below. In particular, finite enumeration over samples at a fixed
list of distributions would not suffice.

\subsection{The two necessary conditions}
Suppose $s>a>b\ge c>0$. Write $J$ for the names other than $a,b,c$,
including $i$. For different labels $u,v$ put $D_{uv}=\partial_u-\partial_v$
and
\[
 S_{uv}=\frac{Q_u-Q_v}{p_u-p_v},\qquad
 N^k_{uv}=\frac{-D_{uv}Q_k}{p_u-p_v}\quad(k\ne u,v).
\]
The quotients extend polynomially at ties by symmetry.
We use $S_{uv}>0$ for positive shares, by pairing transposed samples
(the term with all votes on one of the two names already gives strictness).
Also $N^k_{uv}\ge0$. The last-ballot formula gives
$-D_{uv}Q_k=n(L_{uk}-L_{vk})$.
Exchanging the two challenger counts shows that this difference has the
sign of $p_u-p_v$. Conditional on the counts and a win by $k$, a vote for
the name with more votes has weakly greater effect, averaging over priorities.
A coefficient proof including ties is given in Section~\ref{algebra}.

Set $t_j=p_j+d\ind{j=i}$. For two rivals, subtracting the constant $b$
from every weight in a derivative of $\sum_j Q_j=1$ on the simplex gives
\[
 \frac{-D_{uv}R}{p_u-p_v}
       = S_{uv}+\sum_j(t_j-b)\frac{D_{uv}Q_j}{p_u-p_v}.
\]
Collect three local contributions in each of the two transfers:
\begin{align*}
 A_{ab}&= S_{ab}+D_{ab}Q_a+(b-c)N^c_{ab},\\
 A_{bc}&= S_{bc}+D_{cb}Q_c-(a-b)N^a_{bc}.
\end{align*}
Stationarity and the second-order condition imply
\begin{equation}\label{conditions}
 A_{ab}=\sum_{k\in J}(t_k-b)N^k_{ab},\qquad
 A_{bc}\ \ge\sum_{k\in J}(t_k-b)N^k_{bc}.
\end{equation}
Indeed for $b>c$ both are equalities. For $b=c$ move in direction $e_b-e_c$.
The function is even about zero and the denominator increases at rate two.
Thus the second difference of sides is $-D_{bc}^2R/2\ge0$.
The reference share is $b$ in both equations, so every weight on the right
is nonnegative. Moreover $A_{ab}>0$, since $D_{ab}Q_a\ge0$ by monotonicity.

A single sufficient contradiction, useful even as $c$ approaches zero, is
\begin{equation}\label{single}
             \sum_{k\in J}(p_k-b)N^k_{bc}-A_{bc}>0.
\end{equation}
It drops only the nonnegative $dN^i_{bc}$ from the required lower bound
for $A_{bc}$.

\subsection{Why a worst comparison must lose often}

For $n\ge31$, $d\ge0$ and a strictly leading comparator $i$ on a positive
face of size at least two, write $L=1-Q_i$.
\emph{If the pair is stationary on the face and $L\le1/6$, a binary
trial at the same $d$ has strictly greater regret.}
Thus every worst pair under consideration in this range has $L>1/6$.
The premise of stationarity follows from maximality on the positive face.

Here is the comparison from \notes{20-plurality}{loss-floor}.
Set $g_j=p_i-p_j$, $g=\sum_{j\ne i}g_j Q_j/L$,
$Y_j=L_{ij}$ and $G=\sum_{j\ne i}Y_j$.
At stationarity the gradient identity in \notes{20-plurality}{stationary}
gives $n\sum_{j\ne i}(d+g_j)Y_j\le L$.
Two other bounds are
\[
 g\le\frac98\,\frac{\sum_{j\ne i}g_jY_j}{G},\qquad
 H=-v\,\frac{dQ_i}{dv}
   =n\bigg(vG+\sum_{j\ne i}p_j L_{ji}\bigg)\le nG ,
 \qquad v=1-p_i ,
\]
where the derivative keeps the rival proportions fixed.
For the first bound, freeze $g_j$ and the proportions $r_j=p_j/v$.
Give each rival share $z r_j$ and the leader $1-z$. Integrate the
last-ballot derivatives from $z=0$ to $v$. In the derivative of
$\sum_{j\ne i}g_jQ_j$ divided by $n$, transfers between rivals contribute
\[
 \sum_{\{j,k\}\subseteq\{i\}^{c}}
   (g_j-g_k)(r_j L_{jk}-r_k L_{kj})\le0 .
\]
Indeed for $r_j\ge r_k$ the first factor is nonpositive.
After exchanging the counts, the one-behind terms in the second
factor cancel and the tied-count terms favor $j$. These transfers
cancel identically in the derivative of $L$. Thus at the current pivots
\[
 \frac{L'(z)}n=\sum_{j\ne i}(Y_j+r_j L_{ji}),\qquad
 \frac1n\frac{d}{dz}\sum_{j\ne i}g_jQ_j
 \le\sum_{j\ne i}g_j(Y_j+r_j L_{ji}).
\]
With the rivals held at their original weights $p_j$, the leader has
relative weight $v(1-z)/z$ for $z>0$. The means of the frozen gaps
with weights $Y_j$ and $p_jL_{ji}$ both decrease weakly as the leader
weight increases,
by \notes{20-plurality}{incumbents} and \notes{19-plurality-hazard}{challengers}.
The former requires the increasing weight to dominate both rivals being
compared, as it does here. The latter only orders the two rival weights.
Since $L(0)=0$, integration bounds $g$ by the larger of the two means
at $z=v$. The comparison of these means in \notes{20-plurality}{loss-floor}
uses $p_jY_j\le p_jL_{ji}\le p_iY_j$ at the initial distribution.
The latter bounds also give the estimate of $H$.

At fixed $Q_i$, the quantile comparison of Section~\ref{evaluation}
gives $H$ at least as large as for one rival, since $1/H=-d\log v/dQ_i$.
Starting from one rival, transfer from a largest final coordinate to
each other coordinate up to its final mass. In the binary experiment let
$L_2(h)$ denote loss at gap $h$. Then $H/L=-(1-h)L'_2(h)/L_2(h)$ there,
nondecreasing in $h$ by the binomial integral in \notes{20-plurality}{loss-floor}.
At $h=.9/\sqrt n$ one has $1/6<L_2(h)<.189$ and
$-L'_2(h)>.26\sqrt n$. Thus $L\le1/6$ implies $H/L>1.15\sqrt n$.
The preceding inequalities give
\[
 \sqrt n\,R=\sqrt n(d+g)L
 \le\frac{9\sqrt n\,L^2}{8H}
 \le\frac9{48\cdot1.15}<.164<.75L_2(.75/\sqrt n).
\]
The last expression already omits the nonnegative ambiguity term of
the binary trial. All scalar estimates are given with rational bounds
in \file{proofs/2026-12-20-plurality/loss_floor.py}{loss_floor.py}.

\subsection{One smaller rival}
We record the second shape reduction needed for the central proof.

\begin{lem}\label{one}
If $31\le n\le179$ and $m\ge5$, a counterexample cannot have one smaller
rival and $r=m-2$ equally large rivals.
\end{lem}

\begin{proof}
Give the rivals relative weights $1,\ldots,1,z$ with $0<z<1$.
For $r\ge n^2/2$ use the stationary point theorem
\notes{21-plurality}{residual-sparse}. Its hypothesis $1-Q_i\ge1/6$
holds strictly by the preceding argument. It bounds
the relative leader weight $x$ by $nx/r<3.65$ and exhibits positive
second derivative on the face, using the rival secant and pivot variance
bounds. A maximum is stationary in these coordinates because both $x>1$
and $0<z<1$ are interior. The estimate is uniform in $r$ beyond this threshold.

Now $3\le r<n^2/2$. Write $v_z(q)$ for the total rival share producing
win probability $q$ for $i$. For fixed rival proportions, this is well-defined
for every $0<q<1$, even if $i$ is no longer the leader. Given a loss let
$f$ be the conditional probability that the smaller rival wins.
The conditional mean support gap on a loss is
\[
  1-v_z(q)\left(1+\frac{1-(1-z)f}{r+z}\right).
\]
A bound $f\le F(z)$ therefore gives an upper bound $1-c(z)v_z(q)$
on the gap, with $c(z)=1+(1-(1-z)F(z))/(r+z)$.
The endpoint prices are $c_0=(r+1)/r$ and $c_1=(r+2)/(r+1)$.
Transfer evenly from the $r$ largest rivals to the last, passing through
the given proportions. By Section~\ref{evaluation}, for all $0<q<1$, $c_0v_0/v_z$
strictly decreases and $c_1v_1/v_z$ strictly increases in $q$.
Their minimum is largest at the crossing $q_*$.
Thus it suffices to prove at that single probability
\[
 c(z)v_z(q_*)>1-h_*,\qquad
 B_{r+1,n}(h_*)=B_{r+2,n}(h_*)=q_*,\quad 0<h_*<1 .
\]
Indeed, then some endpoint has strictly larger conditional gap at the
original $q$. Since the original comparator leads, this endpoint gap
is positive. Its trial gives strictly larger regret for the same $d$.

To see that the crossing exists, compare the two trial wins at a
common $h$. At zero the smaller field wins more often. As $h\uparrow1$
consider the least number $\lceil n/2\rceil$ of rival votes allowing a
loss. For $n=2j$ they must agree, and for $n=2j+1$ they can also
split as $j$ and one, giving a tie. Thus the leading coefficient of
loss in $1-h$ for $r$ rivals is proportional respectively to
\[
  \frac{r}{(r+1)^j},\qquad
  \frac{r(1+(j+1)(r-1)/2)}{(r+1)^{j+1}} .
\]
Both strictly decrease for $r\ge3,\ j\ge15$ by logarithmic differentiation.
Hence the larger field wins more often just before one, and~\eqref{ratio}
ensures uniqueness of the interior crossing.

Here are the finite tests, specified in \notes{22-plurality}{crossing}.
Take $D(z)=1+\alpha(1-z)+\beta(1-z)^2$ with nonnegative parameters
chosen separately for each $(n,r)$ and $F(z)=z/((r+1)D(z))$.
At each fixed leader count $j\le n/2$ form the unnormalized polynomials
of loss $\mathcal L_j(z)$ and smaller-rival win $\mathcal C_j(z)$.
Verify $z\mathcal L_j\ge(r+1)D\mathcal C_j$ by coefficient signs after
$z=t/(1+t)$ and clearing denominators. Larger leader counts cannot lose.
The bound therefore survives arbitrary reweighting by leader share.
Next, enclose the crossing and check that assigning the leader share
$1-(1-h_*)/c(z)$ makes its win probability strictly greater than $q_*$.
The cleared polynomial after subtracting $q_*$ has positive coefficients
at powers $1,\ldots,(e+1)n-2$, where $e=1$ for $\beta=0$ and $2$ otherwise.
Its constant and two highest coefficients vanish by the endpoint equalities
and symmetry at $z=1$ (in particular $c'(1)=0$).
The complete \texttt{crossing.cpp} record covers every integer pair in this
range, 958,778 pairs with zero failures. The rounding argument for the
implementation is in the supplement. This is a finite sign calculation,
distinct from checking the inequality on a grid of $z$.
\end{proof}

\topic{A chain of separating inequalities}\label{levels}

We now address $m\ge11$, $40\le n\le179$. By Lemma~\ref{one}
we have $s>a>b\ge c>0$ for the chosen names. Let $\kappa$ be the
total share of the names other than $i,a,b,c$. There are at least seven
such names, all with shares in $[b,a]$. No upper bound on their number
will be needed in the test of this section.

\subsection{Levels and groups}
The two sums in~\eqref{conditions} involve the same unknown weights.
Write them as $\sum_G w_G P_G,\sum_G w_G Q_G^*$ respectively with $w_G\ge0$.
The star distinguishes the second response from an election probability.
There are two allowed splittings.
\begin{itemize}
\item Treat each $k\in J$ separately, with
$(P_G,Q_G^*)=(N^k_{ab},N^k_{bc})/p_k$ and weight $(t_k-b)p_k$.
\item Use one leader group with pair $(N^i_{ab},N^i_{bc})/s$ and
weight $ds$, together with the pool of weight one and pair
$\sum_{k\in J}(p_k-b)(N^k_{ab},N^k_{bc})$.
In particular the leader is also included in this pool.
\end{itemize}
Multiplying a pair by any positive factor and dividing its weight by
the same factor leaves the sums unchanged.

\begin{lem}[Separation]\label{separation}
Suppose that for each group of positive weight and each $\tau\ge0$ there
exists $y\ge0$ such that
\begin{equation}\label{dual}
 A_{ab}-\tau A_{bc}+y(\tau Q_G^*-P_G)>0.
\end{equation}
If $\sum_Gw_G Q_G^*>0$, this contradicts~\eqref{conditions}.
\end{lem}
\begin{proof}
Choose $\tau=\sum w_G P_G/\sum w_G Q_G^*$. The first two terms
sum to a nonpositive number. Hence $\tau Q_G^*-P_G$ would be strictly
positive in every group of positive weight, contrary to summation.
\end{proof}

The denominator is positive here. The leader has weight $s+d-b>0$ before
splitting, and $N^i_{bc}>0$ by the coefficient formula below.
The multiplier $y$ may depend on the group. Requiring a single multiplier
for all groups would impose an unnecessary restriction.

Set $\delta=a-c>0$, $\tau=1+\delta\theta$ and put
\[
 A_1=A_{bc},\quad A_2=(A_{ab}-A_{bc})/\delta,\qquad
 X_1=Q_G^*,\quad X_2=(P_G-Q_G^*)/\delta .
\]
The divisions by $\delta$ have polynomial cancellations before any
numerical evaluation. The trial to be certified is
\begin{equation}\label{level}
 \Phi(\theta,y)=A_2-\theta A_1+y(\theta X_1-X_2)>0,
       \qquad \theta\ge-1/\delta .
\end{equation}
The first left endpoint uses $y=0$ and gives $A_{ab}/\delta>0$.
A list of finite levels $\theta_1,\ldots,\theta_r$ completes the test.
For each successive segment prove~\eqref{level} at both ends with the
same nonnegative multiplier. Close the final ray either by
$\theta_rX_1-X_2>0$ with $X_1\ge0$, or by a final multiplier for which
$\Phi(\theta_r,y)>0$ and $yX_1-A_1>0$.
In the first case increase the multiplier as needed.
Each segment works by affinity, and consecutive closed segments meet.
The levels need not increase.

This construction is valid in any common positive unit for the shares
within a group. Indeed $A_{ab},A_{bc}$ have the same homogeneous degree
$n-1$ and each response pair has a common degree.
The threshold $\tau$ in~\eqref{dual} is unchanged. A change of scale changes
$\delta$, and therefore the coordinates $\theta,y$ of the test.
All endpoints of one chain must be interpreted in one unit.
Different groups can use different units.

\subsection{Polynomial entries}\label{algebra}
For winning count $q\ge1$ let
\[
 f_q(x)=x^q/q!,\qquad
 g_q(x)=\sum_{j<q}x^j/j!+w f_q(x),\qquad 0\le w\le1 .
\]
Given the winner's priority $w$, each tied name loses to it with probability
$w$, independently. Thus $Q_j$ is the integral in $w$ of $n!$ times
the homogeneous degree $n$ part of $\sum_{q\ge1} f_q(p_j)
\prod_{k\ne j}g_q(p_k)$. Calculations on this product precede homogeneous
extraction, with the degree adjusted for derivatives and divisions.
Define, writing $f=f_q,g=g_q$,
\begin{align*}
 S_q(x,y)&=\frac{f(x)g(y)-g(x)f(y)}{x-y}
 =\sum_{\ell<q}\sum_{r+t=q-\ell-1}
 \frac{x^{\ell+r}y^{\ell+t}}{q!\,\ell!},\\
 Z_q(x,y)&=\frac{g(x)g'(y)-g'(x)g(y)}{x-y}.
\end{align*}
The coefficient of $w$ cancels in $S_q$.
From $g-g'=(1-w)f_{q-1}+wf_q$ one obtains, with $S_0=0$,
\begin{equation}\label{Z}
 Z_q=(1-w)S_{q-1}+wS_q
       - w(1-w)\frac{(xy)^{q-1}}{(q-1)!\,q!}
 \ \ge\ (1-w)S_{q-1}+w^2 S_q .
\end{equation}
The inequality holds coefficientwise in $x,y$ for each $w$.
Here $Z_q$ replaces the two $g$ factors in $N^k_{uv}$ when $k$ is the
winner. Extract degree $n-2$ including the factor $f_q(p_k)$. Strict positivity for $k=i$ follows, for odd $n=2q+1\ge3$,
from the $\ell=0$ term of $S_q$ and for even $n=2q\ge4$ from that of
$S_{q-1}$, taking no ballots on other names.

For each $q$ the two local rows arise from
\[
 K(x,z)=
 \bigl[S_q(x,b)+f'(x)g(b)-f(x)g'(b)\bigr]g(z)
                   +(b-z)Z_q(x,b)f(z).
\]
In $A_1$ use $K(c,a)$, and in $A_2$ use $(K(a,c)-K(c,a))/(a-c)$.
For $X_1,X_2$ do the same with $Z_q(x,b)g(z)$,
and supply the factor for the winning incumbent separately.
A swap and polynomial division give all rows, including the continuous
extensions at repeated shares. These are the four tables in
\file{check/tables.py}{tables.py}. The coefficient of each $w^j(1-w)^{3-j}$ is
stored in the factorial basis for $a,b,c$.
They can be computed once for all share boxes.

\subsection{Bounding all remaining names together}\label{outside}
Keep $a,b,c$ and one further name explicit. This fourth name is the
leader for a leader or pool test. For a test of one other name, keep that
name and return the leader to the outside set.
Write $K_0$ for this set's total share.
Thus $K_0=\kappa$ in the first case and $K_0=\kappa+s-p_k$ in the second.
At least seven outside names remain, all with shares at least $b$.
If the leader is outside allow excess $x=s-a$ over the cap $a$ on
one name, and otherwise set $x=0$.

Use one sequence of independent outside ballots, drawn in proportion to
these outside shares. For terms with $t$ explicit ballots, including
ballots consumed by differentiation or cancellation, use the first
$N=n-t$ outside ballots and weight $K_0^N/N!$.
This coupling is legitimate by linearity, separately at every $N$.
Only the maximum outside count $H$ and its multiplicity $r$ matter.
At winning count $q$ multiply by $1,w^r,0$ according as $H<q,H=q,H>q$,
using $(H,r)=(0,0)$ initially. Integrate in $w$ exactly.

At a nonempty prefix let $p$ denote the conditional probability that
the next outside vote goes to a top name. Let $z$ be the probability
of joining the top from one vote behind. For $H\ge2$ put
$\ell=\lfloor(N-rH)/(H-1)\rfloor$. Then
\begin{align}
 rb&\le K_0 p\le ra+x,\qquad
 p\le 1-(7-r)_+ b/K_0,\label{polytope}\\
 K_0z&\le\ell a+x,\qquad K_0(p+z)\le(r+\ell)a+x,\qquad
 p,z\ge0,\quad p+z\le1.\nonumber
\end{align}
Impose also $z=0$ if $\ell=0$, even when $x>0$.
Indeed there are at most $\ell$ names one behind and the excess can occur
only once. At $H=1$ every vote off the top joins it, so set $z=1-p$ and
use just the first line and nonnegativity. From the empty state the first
vote gives $(1,1)$.

There is an extra reward in the pooled test. If an outside incumbent wins,
$H=q$ and its other $r-1$ top names supply the factor $w^{r-1}$.
Summing its weights $p_k-b$ over the possible incumbents gives
$K_0p-rb$, with exactly the same $p$ as in the transition.
This identity holds also at the final prefix by considering a hypothetical
next ballot. In particular the reward remains affine in $p$.

Writing $U_N(H,r;p)$ for the resulting time-$N$ reward, let $V_{n+1}=0$
and set, for $N\ge1$ and a nonempty polygon,
\begin{align*}
 V_N(H,r)=\min_{p,z}\{&U_N(H,r;p)+pV_{N+1}(H+1,1)\\
                    &+zV_{N+1}(H,r+1)+(1-p-z)V_{N+1}(H,r)\}.
\end{align*}
Use the stated polygon or an outer approximation, and the separate
first vote at $N=0$. An empty polygon implies an unreachable state,
even if $rH\le N$. For example, eight distinct votes cannot occur
with seven outside shares all $K_0/7=b$. Assign any finite value to
unreachable states, including those with an empty polygon. The code
always supplies a first trial point, harmless even in that case.
Use zero outside the count range. If $H\ge2$ and $N+1<(r+1)H$ then
$\ell=0$, and at $H=1$ all nontop votes take $r=N$ to $r=N+1$.

For \emph{each actual history} the true probabilities are feasible,
and every successor of positive probability is reachable.
Induction on these histories proves the lower bound without a Markov
assumption on $(H,r)$. The affine minimum is attained at a vertex.
Thus four explicit coordinates suffice for arbitrarily many names.

\topic{When the remaining names have little mass}\label{smallmass}
We close one boundary analytically. This keeps the central calculation in a
bounded region even when almost all support is on a few names.

\begin{lem}\label{tiny}
Suppose $n\ge40$, $s\ge a\ge b\ge c>0$, the remaining names number
at least seven, each has share at least $b$, and their total is $\kappa\le s/9$.
Then~\eqref{single} holds.
\end{lem}
\begin{proof}
Put $x=b$, $y=c$, $\eta=\kappa/s$ and $\zeta=\eta/7$.
Both $x,y$ are at most $\zeta s$.
By~\eqref{Z} it suffices to show
$S_{bc}+D_{cb}Q_c<(s-x)N^i_{bc}$.
At count $q$, the two factors involving $x,y$ on the left combine to
\[
 S_q(x,y)+f_{q-1}(y)g_q(x)-f_q(y)g_q'(x)
 \ \le\ f_{q-1}(x)g_q(y)+f_{q-1}(y)g_q(x).
\]
Indeed in the sum for $S_q$ each monomial with index $\ell$
is at most $x^{q-1}y^\ell$ before its factorial divisor, and there
are $q-\ell$ such monomials. Denote the two resulting integrated
sums on the right by $E_b,E_c$, with all other factors supplied
and degree $n-1$ taken.

Consider $E_b$. Its terms describe a win by $b$ with count $q$,
where one of those ballots is already supplied. Write $j$ for the count
of $i$ and $u$ for that of $c$. Other counts are at most $q$.
First interchange $i$ and $a$ if $a$ has more ballots. This weakly raises
the weight and costs at most a factor two in preimages. If $c$ or
an outside name has more than $i$, exchange $i$ with a largest such name
$r$ using fixed tie priority for this operation. The weight before this
exchange is at most $p_r/s$ times the new weight. For fixed $r$ the operation
is invertible. Tie multiplicity at $q$ has been preserved. Thus
\[
 E_b\le 2(1+\eta+\zeta)E,
\]
where $E$ restricts the sum to configurations with all counts other than
that of $b$ at most $j$.

We compare $E$ term by term with $sN^i_{bc}$ using positive terms in
\eqref{Z}. For $S_k$ we use the monomial
$x^{k-1}y^v/(k!\,v!)$ for the indicated remaining count $v<k$ on $c$.
Keep the count of $a$ and all unchanged outside counts.
In each case, given the case index, the displacement $t$ and any names
whose votes were removed, the image determines the original term.
Thus a ratio bound for each such choice may be summed even if different
choices have overlapping images. Ratios below compare integrated weights.

\begin{enumerate}
\item Write $q+j=2\rho$, $q=\rho+t$, $j=\rho-t$. First suppose neither $c$
nor an outside name has $\rho$ votes, and $u\le\rho-2$.
Give $i$ count $\rho$ and take $(1-w)S_{\rho-1}$ with $v=u$.
For $t=0$, if $g$ of $i,a$ have $\rho$ votes, the priority integrals
are $1/(g+1)$ and $1/[g(g+1)]$. The ratio is $gx/s\le2x/s$.
For $t\ge1$ it is
\[
 2(x/s)^{t+1}
   \frac{\rho!(\rho-1)!}{(\rho+t-1)!(\rho-t)!}
       \le 2(x/s)^{t+1}.
\]
\item Still in the even case with no outside count at $\rho$, suppose
$u=\rho-1$. Then $t\le1$ and
$\rho\ge2$. Otherwise there are at most three ballots without an outside
tie. Give $i$ count $\rho$ and use $w^2 S_\rho$ with $v=\rho-2$.
For $t=0$ the ratio is $(y/s)\rho(g+2)/[(\rho-1)(g+1)]\le3y/s$,
and for $t=1$ it is $3(xy/s^2)\rho/(\rho-1)\le6xy/s^2$.
\item In the even case with $c$ or an outside name at $\rho$, necessarily
$t=0$. Choose this name $r$, preferring $c$ and then a fixed order.
For $\rho\ge2$ remove two votes from $r$, give $i$ count $\rho+1$
and use $(1-w)S_\rho$. The new count $v$ of $c$ is below $\rho$.
At least two names originally tied $b$. The ratio is at most
\[
 (p_r/s)^2\frac{\rho+1}{\rho-1}\frac23\le2(p_r/s)^2.
\]
For $\rho=1$ all ballots are distinct. Give $i$ two votes, use
$(1-w)S_1$ and remove the vote of $c$ if present, along with enough
outside votes to remove two altogether. The ratio for an unordered pair
is $4p_rp_{r'}/(ns^2)$. In either subcase summing costs at most
$2(\eta+\zeta)^2$.
\item Write $q+j=2\rho+1$, $q=\rho+1+t$, $j=\rho-t$. Here $\rho\ge1$.
If neither $c$ nor an outside name has $\rho$ votes, give $i$ count
$\rho$ and take $w^2S_\rho$ with $v=u$. No name was tied with $b$.
At $t=0$ the new integral is at least $1/4$, for ratio at most $4x/s$.
At $t\ge1$ the ratio is at most $3(x/s)^{t+1}$ by the factorial comparison.
\item Otherwise in the odd case $t=0$. Choose $r$ as in case 3, remove
one of its votes, give $i$ count $\rho+1$ and take $(1-w)S_\rho$.
The ratio is $2(xp_r/s^2)(\rho+1)/\rho\le4xp_r/s^2$.
\end{enumerate}

Summing gives $E\le B\,sN^i_{bc}$ with
\[
 B=9\zeta+\frac{5\zeta^2}{1-\zeta}
       +6\zeta^2+2(\eta+\zeta)^2+4\zeta(\eta+\zeta).
\]
The same comparison works with $x,y$ interchanged. Therefore
\[
 E_b+E_c \le
  \frac{4(1+\eta+\zeta)B}{1-\zeta}(s-x)N^i_{bc}.
\]
The factor increases with $\eta$ and is less than $.86$ at $\eta=1/9$.
This proves the strict claim since $N^i_{bc}>0$.
\end{proof}

We can now measure shares in units of $\kappa$. A remaining
counterexample has $s<9$, $b\le1/7$, $s>a>b\ge c>0$ in these units.
The root of the central certificate tree is the closed box
\begin{equation}\label{root}
   (\sqrt a,b,c/b,\sqrt s)\in
    [0,3]\times[0,.143]\times[0,1]\times[0,3].
\end{equation}
Covering this box does not require a positive lower bound on $b$.

\topic{A finite test for the central range}\label{computation}
We describe how to certify strict inequalities over a closed box, including
boxes that reach the boundary where a strict claim is required only for
positive shares. All constants and arithmetic operations in this section
refer to version 4 of \file{check/check.cpp}{check.cpp}.
The companion's \file{check/NOTES.md}{NOTES.md}, Sections 3--8,
gives additional details.

\subsection{From one election to a box}
A leaf marked \texttt{S} requests~\eqref{single}. A leaf marked
\texttt{T} requests~\eqref{level} for the leader and either the pool or
enough individual rival intervals to cover $[b,a]$ throughout the leaf.
An individual test with interval $[k_0,k_1]$ moves the fourth name into
the explicit list and divides through by the new outside mass $1+s-p_k$,
bounded below by $1+s_{\min}-k_1$ before padding. A nonpositive divisor
is rejected. The outside cap on all but the leader is the new upper bound
on $a$, with the additional excess needed to accommodate the upper bound
on $s$. There is also the elementary cap $K_0-6b$ on one outside name.
The bounds in~\eqref{polytope} are relaxed using the lower bound on $b$
and upper bounds on the other shares.

A single linear combination is evaluated at a time. Multiply by a common
positive exponential factor and suppress $n!$. In the four coordinates
$a,b,u=c/b,k$ (here $k$ denotes the fourth share), the factors to approximate
are of the forms
\[
 e^{-r x}x^j/j!,\qquad e^{-t(u-u_0)}u^j ,
\]
where $u_0$ is the interval midpoint. The rates are fixed within a test
and affect the quality of approximation, not the sign.
In particular $b^i c^j/(i!j!)=\binom{i+j}j b^{i+j}u^j/(i+j)!$.
Priority integration remains algebraic. After the fourth name there are
terms $w^l(1-w)^{4-l}$, and with $r'$ additional ties one integrates
these as $(r'+l)!(4-l)!/(r'+5)!$.

For $D$ Chebyshev roots on an interval of width $w_0$, the interpolation
error is at most
\[
 \frac{2(w_0/4)^D}{D!}\sup |f^{(D)}|.
\]
This follows from the monic nodal polynomial. Put
$\pi_j(z)=e^{-z}z^j/j!$, zero for negative $j$.
In the variable $z=rx$, the successive derivatives of $\pi_j$ are finite
differences in $j$. Bound the $D$th derivative by Taylor's formula at the
midpoint through first order with second-order remainder. In the remainder
sum absolute terms using the point nearest each individual mode.
The $u$ factor is treated by the same calculation and a constant rescaling.
For products with respective absolute bounds $b_j$ on the approximants
and errors $e_j$, the error allowance is
$\prod(b_j+e_j)-\prod b_j$. Small discarded terms are charged at their
whole absolute bound.

Use tensor Bernstein coefficients, initially $8,4,6,6$ in the four
coordinates for the single inequality and $8,4,6,4$ for the chains.
A further interpolation reduces the counts to $4,3,5,3$ and $3,4,4,4$
respectively. Elevate the new polynomial back to the old degrees.
The largest positive coefficient of the difference bounds its excess
over the old polynomial. For a term with a minus sign bound the opposite
difference. Include these corrections in the reward before minimizing.

At a fixed election and fixed transition policy, the expected total
reward is linear and nondecreasing in the individual rewards.
The Bernstein weights are nonnegative, sum to one and are common across
states for that election. Thus we can minimize the corrected reward
\emph{separately for each coefficient} and take the least answer.
This allows even different adverse histories for different coefficients.
If an inequality does not pass, the checker may split the cell and require
both halves to pass. It stops after ten such splits along a path.
For a chain the levels, multipliers and unit stay fixed across these splits.

\subsection{Removing a vanishing factor}
For~\eqref{single}, at winning count $q$ every monomial has a factor
$b^{(q-2)_+}$ after $c=ub$. This follows also by examining the nonzero
coefficients of $A_1,X_1$, as the program does. A state with outside
maximum $H$ stores its continuation after removal of $b^{(H-2)_+}$.
The transition to $H+1$ restores one factor of $b$ when $H\ge2$.
The smaller endpoint product is a lower bound for either sign of the
continuation. The same normalization is used when adding the rewards for
counts larger than $H$.

If a cell reaches $b=0$ we need a stronger argument. Fix the other
three coordinates and all outside shares. Suppress the exponential in
$b$ and let $F(b)=\sum_j F_j b^j$ denote the left side of~\eqref{single},
with the remaining common positive factors understood.
Let $B$ be the upper endpoint, $x=b/B$ and $S_j=\sum_{\ell\le j}F_\ell B^\ell$.
For the integer $P$ supplied in the leaf we have
\[
 F(b)\ \ge\
 \sum_{j<P}(x^j-x^{j+1})S_j+
 x^P\left(S_P-\sum_{j>P}|F_j|B^j\right).
\]
This is summation by parts and $x^j\le x^P$ for $j>P$.
It suffices to certify weak nonnegativity of every earlier partial sum
and strict positivity of the last bracket. The certificate needs only
counts through $j+2$ for $S_j$. A zero is possible, for example if
outside votes cannot be sufficiently dispersed.
Evaluate at $B$ even if that value exceeds every feasible $a$ in the box.
The outside names are constrained below only by zero for this evaluation.
In the pool separate the two terms of $K_0p-rb$ before truncating.
The artificial evaluation at $B$ need not correspond to a valid election.

\subsection{Bounds on the remainder}
There are two truncations. For a winning count through the cutoff $C$ in
a leaf, sum the absolute bounds on terms beyond the explicit ballot
cutoff. For the outside portion of the pool, the top shares sum to at
most $K_0$ and there are at most $n-t$ of them. A dropped monomial of
degree above $P$ for the preceding test is charged absolutely at $B$.

For $q>C$, first include the Poisson factors in all shares.
Let $\alpha,\beta$ bound $a,b$ from above. For a single test one uses
$\beta=\min(b_{\max},a_{\max})$ except at the zero boundary, where
$\beta=B$ is essential. Require $C\ge\alpha+2$ when the divided rows
are present, otherwise $C\ge\beta+2$, unless no count is omitted.
With $G$ bounding the fourth name's chance of at most $q$ counts and
$F$ bounding the weighted incumbent factor, the four absolute bounds are
\begin{align*}
 |A_2|&\le(5q+9)\pi_{q-2}(\alpha)G,&
 |A_1|&\le(3+2\alpha)\pi_{q-2}(\beta)G,\\
 |X_2|&\le5\pi_{q-3}(\alpha)F,&
 |X_1|&\le2\pi_{q-2}(\beta)F .
\end{align*}
Here and below these estimates are for the contribution at count $q$.
For a single incumbent the factor is $\pi_{q-1}(k)/q$.
For the pool use $(q+1)\pi_{q+1}(k)+\beta\pi_q(k)+2K_0G$,
maximizing the individual Poisson terms on their intervals.
For the last term, the integral of the tie factor $w^{r-1}$ is $1/r$,
so even with the artificial $B$ the total absolute outside weight after
integration is at most $K_0/r+B\le2K_0$ in the units used here.

For clarity, the bounds follow by summing the absolute coefficients of
the kernels in Section~\ref{algebra}, with the Poisson damping restored.
At $M'=\max(x,y)$, the bound for $S_q$ is $\pi_{q-1}(M')$ by the argument
in Lemma~\ref{tiny}. A partial derivative costs at most
$2\pi_{q-2}(M')$. For the larger variable sum the exponents
$(q-\ell)(q+\ell-1)/2\le q(q-1)/2$. For the smaller variable split off
the term without an extra power of that variable.
Equation~\eqref{Z} gives $2\pi_{q-2}(M')$ for $Z_q$ and
$3\pi_{q-3}(M')$ for a partial derivative.
For $A_1$ at the artificial endpoint $b=B$ the two parts of
$(b-a)f_q(a)$ must be bounded separately. Even when $B>a$,
\[
 (a+B)\pi_q(a)=a\bigl(\pi_q(a)+(B/q)\pi_{q-1}(a)\bigr)
 \le a\le\alpha
\]
since $q>B$. Thus the same bound for $A_1$ holds there.
The divided row $A_2$ averages $(\partial_x-\partial_z)K(x,z)$ along the
segment from $(c,a)$ to $(a,c)$, where $x+z$ is constant.
The two derivatives cost at most $4+3\alpha$ and $5+2\alpha$ in the
stated units. Apply the same argument to $Z_q(x,b)g_q(z)$ for $X_2$.
All estimates can be taken before retaining the required homogeneous degrees,
so factors between zero and one for outside outcomes are harmless.
The detailed coefficient estimates are in \file{check/NOTES.md}{NOTES.md},
Section 6. To return to the interpolation rates, bound the change of
exponential at endpoints in $a,k$ and corners in $b,u$.
At the zero boundary require $C\ge P+2$ when omitting counts.
The omitted terms have powers at least $P$ in $b$ and are charged at $B$
with the $b$ damping removed.

\subsection{Arithmetic and certificate records}\label{records}
The central check uses IEEE binary64 arithmetic with explicit allowances,
extended precision for setting up the interpolation matrices and
integer arithmetic for forming the tables before their final rounding.
In particular it depends on ordinary accurate implementations of
the elementary functions. IEEE arithmetic alone does not specify a bound
for every library function used here.
The arithmetic contract and rounding estimates are in
\file{check/NOTES.md}{NOTES.md}, Section 7, with details on
interpolation in \file{check/ROUNDING.md}{ROUNDING.md}. They use relative errors
below $10^{-11}$ for the elementary exponential factors in the working
range, allowances of $10^{-9}$ against absolute sums at the row stage,
and further allowances at the reward stage. Transition limits are
expanded by a factor $1+10^{-12}$, replacing near-unit upper probabilities
by one to avoid inaccurate complements. A policy has at most 179
transitions. For a sum with nonnegative lower bounds the
answer can be clipped below at zero. This matters for partial sums.

An absolute error \emph{before} multiplication by $e^{350}$ can exceed
a small allowance added afterwards. We therefore require the additional
tests in \file{check/OMISSIONS.md}{OMISSIONS.md}, also on the local trees
below. They check the powers used in contraction, then enclose all
possible subdivisions within each test. They compare the resulting
absolute deficits with spare allowance on the first omitted winning
count or on one specified monomial of $A_1$. For the latter, if $N$
outside votes are cast and each conditional share is at most $\rho$,
the probability that all counts stay below $q\ge2$ is at least
$\prod_{j=0}^{N-1}(1-\rho\lfloor j/(q-1)\rfloor)$ when the factors
are positive: at most $\lfloor j/(q-1)\rfloor$ names can be one vote away.
These are input-specific tests. The proof relies on the arithmetic
model, compiler and implementation.

For each $40\le n\le161$ the final certificate is a binary partition of
\eqref{root}. Internal nodes cut one coordinate strictly inside its interval.
A discarded leaf must lie outside the domain by $s\le a$, $b\ge a$ or
$7b>1$. Every remaining leaf must supply one of the two tests above.
In particular a rival interval cannot be dropped just because its endpoints
seem unlikely under the sampling law.

The recorded evaluation proceeds in two passes. The first attempts every
leaf of a preliminary tree and records all failures. The second reconstructs
the two trees and reuses a positive result only with the identical box
and all identical test parameters at the same $n$. All other final leaves
require arithmetic. Preliminary failures have no evidentiary force.
For example, at $n=145$ there are 50 preliminary failures, including
18 leaves with gaps between rival intervals. The final tree has 363,652
tested leaves, of which 363,358 were carried and 294 were checked in the
second pass. The gap leaves were not carried.

\begin{lem}[Central computation]\label{central}
For $40\le n\le161$ each feasible leaf satisfies~\eqref{single} or
the separating tests of Lemma~\ref{separation}.
\end{lem}
\begin{proof}
The certificate inventory, programs and exact replay instructions are
in \cite{companion}. The 122 final trees have 20,314,590 nondiscarded
leaves. Their completed records show zero remaining failures.
The tree and record audit verifies the structural claims, including reuse.
The arithmetic evidence combines the check on each leaf with the
additional tests above. A direct recomputation on the final trees
can replace reliance on recorded signs.
\end{proof}

Lemmas~\ref{one}, \ref{tiny}, \ref{central} and \ref{separation}
contradict~\eqref{conditions} in the central range.

\topic{Exclusions on the other ranges}\label{ranges}
Here we give the reductions and the precise supplementary calculations
needed to join the central range to the two ends of the problem.
The links in this section refer to the indicated mathematical derivations
of \cite{companion}. They use the same $n$ independent draws, the same
uniform priorities, and the positive face. A comparison with a smaller
field is feasible by extending it by zeros.

\subsection{At most thirty ballots}
For $n=1,2$ we have $Q=p$, so minimizing the sum of squared rival
shares at fixed leader share gives the result.
For $3\le n\le30$ write $q_j=\partial_jQ_i$, $T_j=\partial_jT$ using
the homogeneous sample polynomials. The quantities $T_j+dq_j$ agree at
all positive rivals. Suppose $s>a>b\ge c>0$. The first finite sign is
\begin{equation}\label{det}
 \frac{(T_a-T_b)(q_c-q_b)-(T_b-T_c)(q_b-q_a)}{b-c}>0 .
\end{equation}
Use polynomial division also at $b=c$. Adding $d$ times the row
of first derivatives of $Q_i$ to that of $T$ leaves the numerator unchanged.
When $b>c$ it would vanish by stationarity. At a tie, by symmetry
and stationarity the quotient is
$-\tfrac12(q_b-q_a)D_{bc}^2(T+dQ_i)\le0$, also impossible.

To verify~\eqref{det}, the coefficient of $T_a$ at counts $u$ of total
$n$ is zero unless $u+e_a$ has a unique winner of count $H$. Otherwise,
in the unique-winner case, it is
\[
 \frac{n!}{\prod_j u_j!}\frac{H}{1+\#\{j:(u+e_a)_j=H-1\}} .
\]
This follows by removing the vote that supplies the factor $p_j$ in $T$.
For $q_c$ at counts $v$ of total $n-1$ take $n!/\prod v_j!$ times
the tie weight of $i$ at $v+e_c$.
Group the six signed products by the combined exponents of outside names.
Splitting an outside exponent $t$ between the two rows at $j$ gives
weight $\binom tj$. Their total is at most $2n-4$ by alternation in three
rivals, so the number of available names need not be bounded.
Substitute $a=u'+v'+w'$, $b=v'+w'$, $c=w'$ and cancel the vanishing
factors. The remaining signs, including strictness at a repeated smaller
share, are checked by the coefficient and rescaling tests in
\notes{19-plurality-general}{equal-rivals} and
\notes{19-plurality-general}{certificates}, with integer enumeration
by \texttt{triples.cpp} and \texttt{triples.py}.

This leaves weights $(x,1,\ldots,1,z)$ with $x>1$, $r\ge1$ unit rivals
and $0<z<1$. Set $S=x+r+z$, $B=S^n(1-Q_i)$,
$F=S^n Q_{\rm small}$ and $A=(x-1)B+(1-z)F$.
Then $R=A/S^{n+1}+dB/S^n$.
Put
\begin{align*}
 U&=SA_x-(n+1)A,&W&=SA_z-(n+1)A,\\
 V&=nB-SB_x,&Y&=nB-SB_z,\qquad
 P=(WV-UY)/(1-z).
\end{align*}
We have $V>0$ because increasing $x$ increases $Q_i$ at fixed rival
proportions. The two derivatives of $R$ imply $d=U/(SV)$ and $P=0$.
The numerator defining $P$ vanishes at $z=1$ by symmetry.
Along constant $B/S^n$, $dx/dz=-Y/V$ and the derivative is
$(1-z)P/(S^{n+2}V)$. Thus a maximum requires $VP_z-YP_x\le0$.
The remaining calculation shows on every region either $P$ has a strict
sign, $U<0$, $VP_z-YP_x>0$, or an equal-rival trial strictly beats the
point at $U/(SV)$. It treats individual $r$ and then uses forward
differences for the unbounded tail. See the residual section of
\notes{19-plurality-general}{equal-rivals} and the integer lower bounds
in \notes{19-plurality-hazard}{intervals}. The implementation uses
\texttt{residual.py} through 20 and \texttt{last.py} with
\texttt{intervals.cpp} for 21--30. Both sign tests use overlapping
children so that a point on a division line is interior to a child.

\subsection{Thirty-one through thirty-nine ballots}
With $m\ge5$, Lemma~\ref{one} leaves the triple of Section~\ref{transfers}.
In the indicated ballot range the finite tests give
\[
 D_{ab}Q_a\ge S_{ab},\qquad D_{cb}Q_c\le S_{bc},\qquad
 \frac{N^k_{ab}}{S_{ab}}\le\frac{N^k_{bc}}{S_{bc}}
 \quad(k\in J).
\]
In fact the first two comparisons hold for $31\le n\le179$ and the last
for $3\le n\le39$. They have different proofs. For the first, couple
the outside ballots at each explicit count using prefixes of the same
sequence. The terms with a possible negative sign among the first eight
explicit counts are bounded in a block with neighboring counts through
twelve. The integer sign tests are those of \notes{22-plurality}{upper}.
The second is the reverse secant inequality
\notes{21-plurality}{reverse-secant}. For the last, clear the
denominators, substitute $-D_{uv}Q_k=n(L_{uk}-L_{vk})$ and use the
alternating two-sample coefficient test of \notes{22-plurality}{gaps}.
It groups outside powers of total at most $2n-4$, including the tie limit.

Dividing the first condition in~\eqref{conditions} by $S_{ab}$ gives
a weighted sum at least two. The second, divided by $S_{bc}$, gives a
weighted sum strictly less than two by $(a-b)N^a_{bc}>0$.
But the third comparison orders these sums in the opposite direction.

\subsection{Three and four positive shares}
The calculations in this subsection use no positive lower bound on an
inactive share. With three names write the shares as $a>b>l>0$ with the
first as comparator, win probabilities $A,B,C$, and gaps $\delta=a-b$,
$h=b-l$. Stationarity and the pivot comparison in
\notes{19-plurality-hazard}{odds} imply
\[
 hD_{lb}C\le(B-C)\frac{\delta B+(\delta+h)C}{(a+b)B+lC},
 \qquad \sqrt n\,\delta\le3\sqrt{ab}\le3/2 .
\]
For the size bound, differentiate
$R=(d+\delta)B+(d+\delta+h)C$ along $e_a-e_b$.
There $\dot C\le0$, so $2B+C\ge-(d+\delta)\dot B$.
On a win by $b$ its count is at least $n/3$ and at least that of $a$,
giving $-\dot B/B\ge n\delta/(3ab)$.
The proof in \notes{19-plurality-hazard}{three} uses the first inequality
and comparisons with the trial envelope on the simplex
$(\delta,2h,3l)$ for $n\le143$ (\texttt{finite3.py}).
For $n\ge144$ it conditions on the total of the rival ballots.
A win by $l$ requires that total to be at least $n/2$. The conditional
binary derivative bound, together with the two scalar bounds just given,
makes the feasible trial comparison strict. See also \texttt{odds.py} for the pivot inequality,
\texttt{trial.py} for the trial loss bounds and \texttt{front.py}
for the final rational subdivisions.

With four names through $n=100$, the determinant calculation above has
no outside names and the residual test needs only $r=2$.
See \notes{19-plurality-hazard}{four}. For $101\le n\le10^6$ put
$z=2\sqrt n(p-\mathbf u)$ and $D=2\sqrt n\,d$.
The localization in \notes{19-plurality-hazard}{compact} gives
$D\le3$ and score range below three. For
$F=\sum z_jQ_j+DQ_i$, a transfer between the extreme rivals must have
zero derivative. Divide by their score difference. At the same time
$D+z_i-F$ must be at least $(D+j/40)L_j$ for $0\le j\le60$,
where $L_j$ bounds the trial loss below at gap $j/(80\sqrt n)$.
The common-degree enclosures in \notes{19-plurality-hazard}{quartet}
exclude the intersection,
including arbitrarily small score differences. For $n\ge10^6$
use \notes{19-plurality-hazard}{dense} with $m=4$, including the normal
comparison \notes{19-plurality-hazard}{normal}, the entropy estimate
\notes{19-plurality-hazard}{entropy} and the localization
\notes{19-plurality-hazard}{near}.
Its comparison with normal derivatives includes the explicit finite-sample
error bound. This last step is essential for a conclusion without an
upper limit on $n$.

\subsection{Five through ten positive shares}
We use \notes{23-plurality}{unified/README} on its full domain
$31\le n\le179$. Write $h$ for the weakest name, $t=p_h$, $u_j=p_j/t$,
$x=u_i$, $y=u_a$, $k=m-1$, $r=m-3$, and $S$ for the sum of the remaining
$r$ weights. Thus $1<y<x$ and $r\le S\le ry$.
Rank the names by ballot count, breaking ties by the common random
priorities. For the runner-up $J'$ in this ranking put
$C=Q_h$, $Z_j=\Pr(h\text{ wins},J'=j)$,
$U_j=ntL_{hj}$, $V_j=ntL_{jh}$ and
$\Delta_j=u_j-1+(d/t)\ind{j=i}$.
The two necessary comparisons come from stationarity and from deleting
$h$ and distributing its mass uniformly among the other names.
In particular, with reassignment factor $\gamma$ as specified below,
\begin{equation}\label{deletion}
 \sum_{j\ne h}\Delta_j(U_j+V_j/k-\gamma Z_j)\le(1+1/k)C .
\end{equation}
To see the sources of the three terms, $U_j$ counts in expectation
individual votes whose deletion changes a win by $h$ to a win by $j$.
The reverse pivots enter through the uniform destinations.
Removing $h$ outright exposes the runner-up. The exact integrated identity
and the lower bound on the reassignment gain are in
\notes{21-plurality-subsets}{remove} and \notes{21-plurality-subsets}{half},
with the normalization of \notes{23-plurality}{transfer}, equation (1).
They first give $\gamma=2$.

Conditional on all counts except those of $h,j$, split the remaining
votes between these two names. If they place first and second,
the ceiling of half their total is at least $\ell=\lceil n/m\rceil$.
Comparison of the two central counts with the rest of this binary sum
yields $U_j\ge f(u_j) Z_j$ with
\[
 f(u)=\frac{\ell+1}{2\sum_{v=0}^{\ell}
             u^{-v}\prod_{b=1}^v(\ell+1-b)/(\ell+1+b)} .
\]
The refined version retains a tie correction, as in
\notes{23-plurality}{transfer}, equation (2).
Here $\ell\ge4$. The initial comparison gives $x<32$, then $xy<18^2$.
For the latter step use the lower bound
$G(u)=(u-1)(1/2-5/(3u))>-.35$ on the coefficient of $Z_j$
for nonleaders. If $xy\ge18^2$ then $y>10$, so this bound applies also
at the leader. The $Z_j$ increase in the order of shares. Summing in
this order in~\eqref{deletion} gives
$m\ge G(x)+G(y)-.35(k-2)\ge 2G(18)-.35(k-2)>10$.

For $31\le n\le100$ the sorted-count test \texttt{unigain.cpp} now gives
$\gamma=4/3$ by the integrated lower bound in \notes{23-plurality}{gain}.
There are 11,004,090 sorted tuples. For $101\le n\le179$ keep $\gamma=2$.
Equation~\eqref{deletion}, order and convexity bound $x$ by 12 and 6
in the two cases respectively. Over the resulting continuous ranges
of $(x,y,S)$ the test \texttt{unified.cpp} contradicts the necessary
inequalities (3), (5), (6), (7) of \notes{23-plurality}{transfer}
with the tie and reverse-pivot improvements of its unified supplement.
These are simultaneous bounds on the transfer to the weakest name,
on the sum in~\eqref{deletion}, on the two largest contributions to
that sum and on the pooled transfer. The implementation and rounding
proofs use \notes{22-plurality}{cover-verification}. All 894 pairs of
$n,m$ are covered.

\subsection{Large samples and the preliminary localization}
We next use a different way to control many rivals.
It covers all $n\ge180$ when $m\ge5$ and will also localize the
remaining samples. We give the shared inequalities, domains and source
of each bound. The supplements cited below give the proofs of the
comparison inequalities and the arithmetic for the enclosures.
Here $b,p,t$ denote the shares of $i$, a strongest rival $a$, and a
weakest rival $h$, respectively. In particular $b$ has changed roles
from the three-rival argument. Set
\[
 (s,\lambda,v)=n(b,p,t),\quad \delta=1-t/p,\quad \nu=n/m,
 \qquad A=Q_a,\quad C=Q_h .
\]
We must rule out $\delta>0$. We may take $d<1/2$ by the profile comparison
\notes{19-plurality-hazard}{pairs}, using also the decrease of the
slope in the field size for $n\ge5$ \cite[Section 15]{cutoff}. In applying it at $d\ge1/2$, we would have
$c_m<1/d\le2$. Its extra hypothesis at $n\ge101$ follows because
$c_{m,n-1}\le c_{m,n}=c_m$. Adding a uniform vote to a largest cell increases
the maximum by one, with probability at least $1/m$.

For each $j$ write $\Delta_j=p_j-t+d\ind{j=i}$ in share units.
Stationarity gives the same number
\begin{equation}\label{stlarger}
 \tau=Q_j-\ind{j=i}+n\sum_{l\ne j}(\Delta_j-\Delta_l)L_{jl}
\end{equation}
for every $j$. Here $L_{jl}$ is the probability that adding a vote
for $j$ to $n-1$ votes displaces $l$ with priorities fixed.
The common derivative is nonpositive by
\notes{20-plurality}{stationary}. Write $J'$ for the runner-up on $n$
votes, $\mu_j$ for the conditional mean winning count on wins by $j$, and put
\[
 H_j=\frac{np_j\sum_{l\ne j}L_{jl}}{Q_j},
 \qquad Z=\E[\Delta_{J'}\ind{h\ {\rm wins}}],
 \qquad \rho=\frac{t(C-\tau)}{Z}.
\]
Thus $\rho$ compares the cost of the individual pivotal votes for $h$
to that of removing $h$ completely. Deletion bounds how large it can be.
The tilt and pivot inequalities bound it in the opposite direction.
For example, putting $u=\min(H_h,\rho)$ and writing $g$ for the inverse
fraction of runner-up cost guaranteed after reassignment,
the deletion test includes
\begin{equation}\label{weak}
 (u-g)(1-mt)\le mt
\end{equation}
under the conditions of \notes{21-plurality-pivots}{deletion}.
Keeping the reverse pivots strengthens this test.
A crucial third mean is that of the winning count weighted by the
integrand defining $Z$.

To see how a continuum of other shares can be handled, condition on
the prospective winner's count $k$ and priority. The other counts must
respect individual caps. In comparing adjacent values of $k$, relaxing
all caps costs at least a product of one-name probability ratios.
Indeed, the ratio for one relaxed cap is larger when other caps have
already been imposed, by conditioning on the number of votes left for
those names. The precise weighted and tie versions are in
\notes{21-plurality-closure}{caplift} and
\notes{21-plurality-closure}{weighted-cap}.
In the hard-cap calculation, for a binomial variable with successive mass
ratio $r_j$, its probability $u_j$ of equaling $j$ conditional on being
at most $j$ obeys
\[
 u_0=1,\qquad u_j=\frac{r_j u_{j-1}}{1+r_j u_{j-1}}.
\]
Lower bounds on the ratios thus upper-bound the cumulative probability
ratios $1-u_j$. One can keep only opponents of known minimum weight,
then compare the resulting one-dimensional count laws by successive
ratios. In the weighted case a separate discount on the upper tail is
required. These comparisons bound the three means without enumerating
either $m$ or the entire list of shares.

\begin{center}
\begin{tabular}{@{}rll@{}}
\toprule
Ballots & Supplement & Main restriction used\\
\midrule
$\ge 10^6$ & \notes{21-plurality-subsets}{million} & common count threshold and trial\\
$250000$--$999999$ & \notes{21-plurality-subsets}{quarter} & finite binomial corrections\\
$200000$--$249999$ & \notes{21-plurality-subsets}{refined} & refined conditional bounds\\
$40000$--$199999$ & \notes{21-plurality-closure}{forty} & counts on changes of winner\\
$10000$--$39999$ & \notes{21-plurality-closure}{ten} & challenger and threshold bounds\\
$5000$--$9999$ & \notes{21-plurality-closure}{five} & smallest positive share\\
$2000$--$4999$ & \notes{21-plurality-closure}{two} & support from wins at count $\ge2$\\
\bottomrule
\end{tabular}
\end{center}

Each row excludes an unequal worst pair, taking larger sizes as settled.
The top row is uniform in $n$ beyond the indicated endpoint. Its finite
checks choose thresholds in a bounded set of parameters.
This is where the proof covers arbitrarily large samples.
For the two bottom rows the restriction $\lambda<240$ uses also
\notes{21-plurality-closure}{dense}. The support and sparse estimates
\notes{21-plurality-closure}{support},
\notes{21-plurality-closure}{sparse} and
\notes{21-plurality-closure}{tiny} preclude a loss of control as $t\to0$.

For $31\le n<2000$ these restrictions, those in
\notes{21-plurality}{README}, and
\notes{21-plurality-closure}{hundred} leave
\[
 mt>.01,\quad m<16n^2,\quad .025<\lambda<100,\quad
 1.003\lambda<s<149,\quad s-\lambda<49.
\]
Independently, $1-Q_i>1/6$ by the stationary worst-pair argument
in Section~\ref{transfers}. By the ordering of $Q_j/p_j$ among rivals
(\notes{19-plurality-hazard}{shares}), $A/p\ge (1-Q_i)/(1-b)>1/6$. A win by $a$ requires its count to reach that of $i$.
Applying the exponential moment bound with multiplier $\sqrt{b/p}$ to
their count difference gives
\[
 (\sqrt{s}-\sqrt{\lambda})^2\le\log(1/A)\le\log(12000/\lambda).
\]
The two calculations of \notes{21-plurality-scores}{verify} exclude first
$\lambda\ge35$ and then $\nu\ge35$ with $\lambda\le35$.
They bound the means just described and use the displacements
in~\eqref{stlarger} to compare opponents under different winning laws.
Consequently
\begin{equation}\label{smallregion}
 \nu<35,\quad .025<\lambda<35,\quad
     1.003\lambda<s<70,\quad 0<s-\lambda<35 .
\end{equation}
For the last bound use $2\sqrt{\lambda\log(12000/\lambda)}
+\log(12000/\lambda)$, splitting at 10 and using monotonicity above 10.

Finally, cover the three coordinates $(\lambda,s-\lambda,\delta)$.
For $250\le n\le1999$ use
\notes{21-plurality-pivots}{verification} with
\notes{21-plurality-pivots}{ties} and \notes{21-plurality-pivots}{blanks}.
The smaller $n$ gets, the more important wins with one or two votes become
in~\eqref{weak}. The blank-ballot comparison retains votes that would
otherwise be discarded in bounding the cost of a deletion.
For $180\le n<250$ use also \notes{21-plurality-tilts}{verification},
\notes{21-plurality-tilts}{additional} and
\notes{21-plurality-tilts}{small}. Two estimates of $\log(A/C)$, one
exchanging $a$ and $h$ and the other increasing the share of $h$,
give further restrictions on pivotal probabilities.
These tests cover overlapping sample intervals with endpoints included.
There are no remaining boxes in either calculation.

\topic{Filling the interval from 162 to 179}\label{seam}
One reason to keep both methods is visible here. The comparison of
conditional counts becomes weak on particular small regions.
The level tests remain effective there even when a full-domain
calculation would be expensive.
We apply both to the same worst comparison. By the earlier sections
only $m\ge11$ need be considered, and there are at least two rivals
below the strongest one.

\subsection{Conditional counts}
Use~\eqref{smallregion} and the three coordinates of the tilt estimates.
The covering starts at $\lambda=3/128$, ends at 35, and takes the
lead from 0 to 40 and $\delta$ from 0 to 1. In particular it includes
both extreme ratios even though $0<\delta<1$.
The supplementary proof
\notes{31-plurality-162-179}{below-180/README}, Section 2, gives the changes
to the estimates for $n\ge180$. We spell out two of the scale changes,
since using the old constants here without modification could invalidate
the join.

When $\nu\ge.94$, write $m_1=\lfloor50n/47\rfloor$, $B=70/n+1/2$,
$F=18B(m_1+1)n/.00085$. Then $m\le m_1$ and $\max_j\Delta_j<B$.
If either the ordinary mean on a win by $h$ or its runner-up weighted
version is less than 3, its normalizing mass (after rescaling the weight
by $1/B$ in the second case) is at least $v/F$. Indeed the pivotal
charge $t(C-\tau)$ is at most three times $B$ times this mass,
where $-\tau>.00085/(6(m+1))$ by the deletion comparison.
Let $p_1,p_2$ be the occupancy bounds of
\notes{21-plurality-tilts}{small}, so the probabilities of winning with
one or two votes are bounded by $vp_1/n$ and $v^2p_2/2$.
The shortfall from 3 is at most
\[
             2p_1F/n+vp_2F/2.
\]
This bound retains the upper endpoint of $v$. It is used under
$\nu\ge.94$ to derive a contradiction in the boxes where the test
forces $\nu<.94$. It is never applied directly below $.94$.

For $1/2\le\nu<.94$ and $v\le.09$, the first-count estimate gives
\[
 u\ge .999\frac{2(n-2)}{n-1}\left(1-\frac v{3(1-v/n)}\right),
 \qquad g\le\frac{2}{2-\nu^2/(1-\nu/n)} .
\]
The strict reverse of~\eqref{weak} follows by setting $v=.09$ and
subdividing the $\nu$ interval in steps of $.005$. Bound $g$ at the
right endpoint and $mt=v/\nu$ at the left in each interval.
This conclusion is used only with the preceding test for $\nu<.94$.
The remaining changes include new small-$v$ cutoffs for the leader,
a preliminary mean $1+((n-1)/40)/(2+(n-1)/40)$ for $a$, the blank-vote
bounds $1/3-4/n$, $5/7-4/n$ rounded down, and a count limit
$J=\lfloor(n-3)/3\rfloor$ so $3J+2<n$.
The exact inequalities and the joint-moment calculation at small $v$
are checked at each integer by \texttt{constants.py} before the
interval calculation in \texttt{below180.cpp}.

\subsection{From residual boxes to level tests}
The first calculation either excludes a box or records it in full
as unresolved. The last range, 175 through 179, leaves none.
For all other ranges the following is a sample of the accounting.
The last column counts level-test leaves inside the indicated calculation,
including all regions needed for each integer $n$.

\begin{center}
\begin{tabular}{@{}rrrrr@{}}
\toprule
$n$ & Excluded & Unresolved & Regions & Tested leaves\\
\midrule
162 & 1,742,721 & 567,222 & 4 & 3,070\\
167 & 428,772 & 41,868 & 1 & 90\\
172 & 226,836 & 4,305 & 1 & 42\\
173--174 & 207,027 & 128 & $1+1$ & $24+29$\\
175--179 & 192,149 & 0 & 0 & 0\\
\bottomrule
\end{tabular}
\end{center}
For instance, each of the 128 unresolved boxes at 173--174 maps into
\[
 5.57\le\lambda\le5.66,\qquad 3.17\le s-\lambda\le3.26,\qquad
 1.60\le v\le1.64 .
\]
For a printed box $[l,L]\times[e,E]\times[f,F']$ test containment
of $[l,L]\times[e,E]\times[l(1-F'),L(1-f)]$, enlarging each interval
by $10^{-6}$ at both ends. The first four endpoints are printed with
nine significant digits, the last two with twelve. On the indicated
scales the enlargement covers both conversion errors and the error in
forming the endpoints of the product. This containment test is repeated
for \emph{each} $n$ of the range.

Return now to the shares $(a,b,c,s')$ of Section~\ref{computation},
where $s'$ denotes the leader and the total outside weight is one.
The coordinates just tested are
\[
          \frac{n}{1+a+b+c+s'}(a,s'-a,c).
\]
This is also the map used in \texttt{check\_spot.cpp}. A leaf can be
discarded in addition to the ordinary exclusions only when its image
misses the prescribed closed region. The program bounds the denominator
at opposite corners, widening the scale factors by a relative $10^{-11}$
and allowing $10^{-9}$ in the lead comparison. These margins cover the
few rounded products and sums on the normalized cube. In particular,
when the computed upper bound on $s'-a$ is nonpositive, possible
rounding errors cannot reach the smallest positive lead of any region.
The ordinary level inequalities are unchanged. Each of the 26 region
trees passes. See \file{check/extension.py}{extension.py} for the
individual counts, containment test and replay of both calculations.
A separate check in \file{check/spot_exact.py}{spot_exact.py}
uses rational arithmetic for the binary cuts and printed decimal regions.

\begin{proof}[Conclusion of the proof of Proposition~\ref{exclude}]
For at most thirty votes the determinant and residual tests exclude
unequal rivals. Otherwise three and four positive shares have their
own exclusions. With at least five positive shares, the secant tests
cover 31--39 votes and the count estimates cover 180 or more.
Of the remaining comparisons, those on at most ten positive names are
excluded by~\eqref{deletion} and the associated transfer tests.
On larger supports Lemma~\ref{central} and the preceding two-stage
calculation exhaust 40--161 and 162--179 respectively, contradicting
the necessary conditions for a maximum.
\end{proof}

\topic{What is verified}
The value theorem uses a written proof with computer-assisted inequalities
and partial formal verification. The mathematical supplements in
\cite{companion} are part of that proof. The entry points are
\file{PROOFS.md}{PROOFS.md} for the implications and
\file{VERIFY.md}{VERIFY.md} for replay. The repository also supplies
the rational evaluator, which needs no proof data.

\subsection{Formal implications}
The Lean model has arbitrary randomized rules on ordered samples from a
finite type, with the inactive names still present. Ten modules from
the earlier cutoff package supply, among other things, the permutation
argument, existence of a worst pair for a fixed rule, the derivative
test at the uniform distribution and the replacement implication.

The new theorem \texttt{Votes.Formula.maximum} proves equality of
the minimax value and the maximum over $k,h$, with $B$ defined by the
sum of the largest-count weights on ordered $k$-letter words divided by $k$.
It takes three inputs. These are the endpoint bound for every field size,
strict leadership below the cutoff for the available field, and
Proposition~\ref{exclude} below the respective cutoffs on positive faces.
The proof deletes inactive names, derives the active cutoff restriction,
and accounts for every field and gap. Theorem \texttt{Votes.occupancy}
supplies the sum identity. \texttt{Votes.Formula.worst\_iff} proves
the characterization of every worst pair below the cutoff with the
same external inputs. The first two inputs come from \cite{cutoff}.
The proof of the third occupies most of the present work.

Theorem \texttt{Levels.incompatible} checks the separation argument from
chains of real inequalities including the limiting rays. The module
\texttt{Signed} derives the factored responses from ordered Plurality
by reflection at the tie. In \texttt{Votes.Transfer}, the theorem
\texttt{necessary} proves both conditions in~\eqref{conditions}, even
when $b=c$. Theorems \texttt{by\_name} and \texttt{by\_pool} turn
the corresponding real tests and signs into a contradiction.
\texttt{Outside.caps} derives constraints on transition probabilities
from individual bounds. \texttt{Outside.envelope} combines these bounds with the induction
on actual count histories from a local inequality.
\texttt{Outside.from\_edges} reduces this inequality to the tests at
the vertices of the polygon of necessary transition bounds.
\texttt{Prefix.positive} gives the polynomial sign from the cumulative
coefficient tests.
These results do not establish the three inputs or decide the
inequalities on the boxes.
In particular the passage from these derivatives to checker inputs,
the interval and floating-point estimates, and the implementations of
the tests require the mathematical and computational evidence above.

For the report model of Section~\ref{payoffs}, the proof in
\texttt{Votes.Corners} checks feasibility of~\eqref{improved} in
\texttt{probability}. Its theorem \texttt{finite\_saving}
gives the regret bound in~\eqref{discount} for two independent draws from any finite report
law satisfying the cap on each report, at $d=0$.
The full equivalence and the argument for general laws are written proofs.

\subsection{Computational evidence}
A direct check of a final tree tests its geometry and recomputes all
requested bounds. A shorter audit can check the coverage, recorded answers
and allowed reuse for every tree, compare the binary tables against a
separate calculation using integer quotients, and check the link between
the residual boxes and the local trees. The exact interval coverage
and underflow tests in \texttt{records} are required with either
recorded or recomputed signs. Lean does not model the numerical execution.
The companion distinguishes recorded runs, fresh replays and small fault
tests. No claim is made here of a second independent execution of every
arithmetic test. Failure to settle a box would leave an obligation in
the proof, even if a search on a fine grid gave the asserted answer.

\subsection{Acknowledgment and disclosure}
The research and writing were primarily AI-generated under Joshua Nunley's
direction. Anthropic Claude produced the central certificate argument,
programs and checks, including the extension below 180 ballots.
OpenAI Codex contributed earlier mathematical and formal work, the
present exposition, additional proofs, verification programs and Lean
modules. Machine review and reruns are distinct from human review.
The author reports no human checking or understanding of the proofs
to date.

\end{document}